\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\hypersetup{pdftitle={A digit correction for alternating moments of Apery-like polynomials},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]

\newtheorem{corollary}[lemma]{Corollary}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\proofat}[1]{\hfill\textup{\hyperref[#1]{Proof in Section~\ref*{#1}.}}}
\title[Descent for alternating moments]{A digit correction for alternating moments of Ap\'ery-like polynomials}
\date{December 30, 2026}
\subjclass[2020]{Primary 11A07. Secondary 11B65, 33C05}
\keywords{Supercongruences, binomial sums, Ap\'ery-like polynomials, prime powers, odd moments}
\begin{document}
\begin{abstract}
We compare two alternating sums of lengths $pM$ and $M$ with complementary upper parameters. For every odd prime $p$ and $r=v_p(pM)$ we compute the first correction to the affine moment modulo $p^{3r+1}$. For $p\ge5$ its coefficient factors into a short alternating harmonic sum and two adjacent values of an Ap\'ery-like polynomial at the shorter length. At $p=3$ an additional term can occur only at $r=1$, and we compute it explicitly. The calculation passes to every odd restricted power series in $2k+1$. For lengths $p^r$ only two digits of the parameter enter the correction. We also give a companion formula for truncated Gauss hypergeometric sums and an example showing that the correction is necessary at every height.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
For an odd prime $p$ we use the valuation normalized by $v_p(p)=1$ with $v_p(0)=+\infty$, the ring $\Zp$ of $p$-adic integers and the absolute value $|p|_p=p^{-1}$. Write
\[
 A_j(x)=\binom{x}{j}\binom{x+j}{j},\qquad
 V_k(x)=\sum_{j=0}^k A_j(k)A_j(x),\qquad b_x=1+2x(x+1).
\]
Here $j,k$ are nonnegative integers and $x\in\Zp$. We use
$\binom{x}{j}=\prod_{i=0}^{j-1}(x-i)/j!$ and the empty product is one.
Binomial polynomials take integral values on $\Zp$ by continuity from nonnegative integers. In the recurrence convention of \cite{Odd} the argument of the polynomial $v_k$ is $b_x$. We verify the recurrence directly below.

For a positive integer $N$ and a weight $P$ on $\Zp$ define the signed sum
\[
 S_N(x;P)=(-1)^{N-1}\sum_{k=0}^{N-1}(-1)^k P(2k+1)V_k(x).
\]
Write $Y$ for the identity weight $Y(y)=y$, and set
\[
 W_N(x)=S_N(x;Y)/N,\qquad B_N(x)=V_N(x)+V_{N-1}(x).
\]
The integrality of $W_N$ follows from Lemma~\ref{newton}. The sign in $S_N$ permits even as well as odd lengths. Later the factor $N$ in $S_N(x;Y)=N W_N(x)$ will increase the modulus by precisely $v_p(N)$ powers of $p$. In particular a congruence for the normalized sum and one for the original moment have different precisions when $p\mid N$.

Fix $M\ge1$, $N=pM$ and $r=v_p(N)$. Write
\[
 x=a+pt,\quad 0\le a<p,\quad t\in\Zp,\qquad
 H_a=\sum_{s=1}^a\frac{(-1)^{s-1}}{s^2},\quad H_0=0 .
\]
Thus $a$ is the first base-$p$ digit of $x$. Write $t=b+pu$ with
$0\le b<p$ and $u\in\Zp$. Define
\[
 C_p(M,t)=
 \begin{cases}
 V_{\lfloor M/3\rfloor}(u),&p=3,\quad 3\nmid M,\quad b=1,\\
 0,&\text{otherwise}.
 \end{cases}
\]
Only the residue of $C_p(M,t)$ modulo $p$ will be used. For instance
$C_3(1,1)=1$.

\begin{introtheorem}[Affine descent]\label{aff}
For every $x\in\Zp$ we have
\begin{equation}\label{Main}
 W_N(x)\equiv (-1)^a\big(W_M(t)-N^2(H_a B_M(t)+C_p(M,t))\big)
                    \pmod {p^{2r+1}}.
\end{equation}
In particular the term $C_p(M,t)$ vanishes whenever $r\ge2$.
\proofat{descent}
\end{introtheorem}
For example $x=1$ gives $V_k(1)=1+2k(k+1)$ and $W_N(1)=2N^2-1$.
Indeed $A_j(1)=0$ for $j>1$ and $A_1(1)=2$. Formula \eqref{W} below reduces to $1-2(1-N^2)$, also valid at $N=1$ because the second summand is zero. Here $W_M(0)=1$ and $B_M(0)=2$. The first term alone in \eqref{Main} is $-1$, so the omitted quantity is exactly $2N^2$. Dropping the correction loses a digit for every $r$. After multiplying by $N$ the error of the uncorrected affine descent has valuation exactly $3r$ in this example.

Write $\Zp\langle y\rangle$ for the ring of restricted series $\sum_{i\ge0}c_i y^i$ with $c_i\in\Zp$ and $|c_i|_p\to0$. For an even restricted series $G$ define
\begin{align}
 (\mathcal T_x G)(y)
 &=\left(\frac{y-1}{2}\right)^3G(y-2)
   +y\left(\frac{y^2-1}{4}+b_x\right)G(y)\notag\\
 &\hspace{10mm}+\left(\frac{y+1}{2}\right)^3G(y+2).\label{op}
\end{align}
This is an odd restricted series. For fixed $x$, the scalar and series in the next statement depend on the weight only.

\begin{introtheorem}[Odd weights]\label{odd}
Every odd $P\in\Zp\langle y\rangle$ has a unique expression
$P=dY+\mathcal T_x G$ with $d\in\Zp$ and $G$ even in $\Zp\langle y\rangle$. Then
\begin{align}
 S_N(x;P)&\equiv (-1)^a d\,p S_M(t;Y)\notag\\
 &\quad+N^3\big(G(1)-(-1)^a d H_a\big) B_M(t)\notag\\
 &\quad-(-1)^a d N^3 C_p(M,t)
                    \pmod {p^{3r+1}} .\label{oddmain}
\end{align}

\proofat{weights}
\end{introtheorem}

\subsection*{Relation with earlier results}
Zhi-Hong Sun's moment problems \cite[Conjectures 3.22, 3.26, 3.33 and 3.34]{Sun} include the parameters $x=-1/e$ with $e=2,3,4,6$. In \cite[Sections 16--17]{Periods} the notation $v_k^*(u)$ corresponds to $V_k(-u)$. That work treats the second and third moments at prime length, gives an affine congruence modulo $p^3$ for general $u$ and calculates the next affine digit at $e=2,3$. The bilinear sums in \cite{Odd} use products of two polynomials. Here we study a single polynomial with alternating sign. The new comparison concerns arbitrary lengths $pM$, the explicit correction at every height and its extension to odd restricted weights. The proof works for each odd prime and uses no complex multiplication evaluation. For other prime-power recursions obtained from basic hypergeometric series see Guo and Zudilin \cite{GZ}.

\section{Proof strategy and dependencies}
We first compress strings of $p$ terms in a Gauss sum. Summation by parts trades the valuation of a block index against the denominator in a difference of weights. Changing the lowest digit of $x$ produces $B_M(t)$. An adjoint recurrence then treats odd weights without dividing by their degree.
\begin{center}
\begin{tikzpicture}[font=\footnotesize,node distance=9mm and 8mm,
 n/.style={draw,rounded corners,align=center,text width=36mm,minimum height=11mm},
 h/.style={n,thick,fill=black!7},
 e/.style={-{Stealth[length=2mm]}}]
\node[n] (f) {Gauss sums\\Lemma~\ref{gauss}};
\node[n,right=of f] (w) {Zero digit\\Lemmas~\ref{zero}, \ref{three}};
\node[n,below=of f] (v) {Finite identities\\Lemma~\ref{newton}};
\node[h,right=of w] (a) {Theorem~\ref{aff}\\affine descent};
\node[n,below=of w] (b) {Adjacent digits\\Lemma~\ref{digit}};
\node[n,below=of v] (r) {Recurrence\\Lemma~\ref{rec}};
\node[n,right=of r] (d) {Odd division\\Lemma~\ref{div}};
\node[h,right=of d] (o) {Theorem~\ref{odd}\\odd weights};
\draw[e](f)--(w);\draw[e](v)--(w);\draw[e](v)--(b);
\draw[e](b)--(a);\draw[e](w)--(a);\draw[e](a)--(o);
\draw[e](d)--(o);\draw[e](r.south)--++(0,-.36)-|(o.south);
\end{tikzpicture}
\end{center}
All nodes are proved below.

\section{Two elementary kernels}
For $j\ge0$ define
\[
 f_j(x)=(-1)^j A_j(x),\qquad
 D_j(x)=\prod_{i=1}^j(1-x^2/i^2)
       =(-1)^j\binom{x-1}{j}\binom{x+j}{j}.
\]
Both are integral on $\Zp$, even if the individual factors in the product for $D_j$ have negative valuation. To verify the product formula, pair $(i-x)/i$ with $(i+x)/i$ and extract the $j$ minus signs from the first factors. Set $D_{-1}(x)=0$. For $j\ge1$ we have
\[
 (-1)^j A_j(x)=\frac{(-1)^j}{(j!)^2}
 x(x+j)\prod_{i=1}^{j-1}(x-i)(x+i).
\]
Replacing $x$ by $x-1$ moves the unpaired factors to $x-j$ and $x$. All the remaining pairs are unchanged. Consequently
\begin{equation}\label{kern}
 f_j(x)=-\frac{x(x+j)}{j^2}D_{j-1}(x),\qquad
 f_j(x-1)=-\frac{x(x-j)}{j^2}D_{j-1}(x).
\end{equation}
For $K\ge1$ let $F_K(x)=\sum_{j=0}^{K-1} f_j(x)$. Adding the two equations in \eqref{kern} gives
\[
 f_j(x)+f_j(x-1)=-2x^2 D_{j-1}(x)/j^2
                 =2(D_j(x)-D_{j-1}(x)).
\]
The outer equality holds at $j=0$ as well because $f_0=D_0=1$ and $D_{-1}=0$. Summing it through $j=K-1$ gives
\begin{equation}\label{cont}
 F_K(x)+F_K(x-1)=2D_{K-1}(x).
\end{equation}

\begin{lemma}\label{newton}
For all positive integers $N$,
\begin{align}
 W_N(x)&=\sum_{j=0}^{N-1}f_j(x)D_j(N),\label{W}\\
 \tfrac12 B_N(x)&=\sum_{\ell=0}^{N-1} D_\ell(N)
                  \big(f_\ell(x)-f_{\ell+1}(x)\big),\label{B}\\
 W_N(x)+W_N(x-1)&=2N^2\sum_{j=1}^N
                  \frac{D_{j-1}(N)D_{j-1}(x)}{j^2}.\label{step}
\end{align}
\end{lemma}
\begin{proof}
For each $j\ge0$ we have
\[
 (k+1-j) A_j(k+1)+(k-j)A_j(k)=(2k+1)A_j(k).
\]
Indeed the first term equals $(k+1+j)A_j(k)$ for $k\ge j$. Both sides vanish for $0\le k<j$, including the zero prefactor at $j=k+1$. To make the signs explicit let $C_k=(k-j)A_j(k)$ with $j$ fixed. The summand on the left is $C_{k+1}+C_k$. Hence
\[
 \sum_{k=0}^{N-1}(-1)^k(2k+1)A_j(k)
   =C_0+\sum_{k=1}^{N-1}\big((-1)^{k-1}+(-1)^k\big)C_k
       +(-1)^{N-1}C_N.
\]
For $j>0$ we have $A_j(0)=0$, and for $j=0$ the factor $k-j$ vanishes at zero. Thus $C_0=0$ in both cases. By
$(N-j)\binom Nj=N\binom{N-1}j$, the last term after multiplying by
$(-1)^{N-1}$ equals $(N-j)A_j(N)=N(-1)^jD_j(N)$.
Multiply by $A_j(x)$ and sum over $j<N$ to obtain \eqref{W}, extending the telescoping in \cite[Section 16.1]{Periods}.
For \eqref{B}, the signs in $f_j(N)f_j(x)$ cancel. The same holds with $N-1$ in place of $N$. Since $A_N(N-1)=0$, both finite sums may stop at $N$, and we obtain
\begin{align*}
 B_N(x)&=\sum_{j=0}^N\big(f_j(N)+f_j(N-1)\big)f_j(x)\\
 &=2\sum_{j=0}^N (D_j(N)-D_{j-1}(N))f_j(x)\\
 &=2\sum_{\ell=0}^{N-1}D_\ell(N)\big(f_\ell(x)-f_{\ell+1}(x)\big).
\end{align*}
Here we discarded $D_N(N)=0$ from the first sum and $D_{-1}(N)=0$ from the second. The last $f_N(x)$ is retained.

To prove \eqref{step}, add the two versions of \eqref{W} and use the difference before \eqref{cont}, now in the argument $x$. After shifting one index we find
\begin{align*}
 \tfrac12\big(W_N(x)+W_N(x-1)\big)
 &=\sum_{\ell=0}^{N-1}D_\ell(N)\big(D_\ell(x)-D_{\ell-1}(x)\big)\\
 &=\sum_{j=1}^N D_{j-1}(x)\big(D_{j-1}(N)-D_j(N)\big).
\end{align*}
The last difference is $N^2D_{j-1}(N)/j^2$ by the product formula, also at $j=N$. All divisions so far are identities in characteristic zero.
\end{proof}

\section{The Gauss sum and the zero digit}
Put $\delta=1$ for $p\ge5$ and $\delta=0$ for $p=3$. For every $K\ge1$ the units $1\le i<pK$ consist of $K$ full sets of nonzero residues modulo $p$. The sum of their inverse squares vanishes modulo $p$ for $p\ge5$, by summing squares. For $z\in p\Zp$ it follows that
\begin{equation}\label{units}
 \prod_{\substack{1\le i<pK\\p\nmid i}}(1-z^2/i^2)
           \equiv1\pmod{p^{2v_p(z)+\delta}}\qquad(z\ne0).
\end{equation}
For clarity, the term of degree two is
\[
 -z^2\sum_{\substack{1\le i<pK\\p\nmid i}}\frac1{i^2},
 \qquad
 \sum_{\substack{1\le i<pK\\p\nmid i}}\frac1{i^2}
 \equiv K\sum_{u=1}^{p-1}u^2
 =K\,\frac{(p-1)p(2p-1)}6 \pmod p.
\]
Inversion permutes the units modulo $p$. The last integer is zero modulo $p$ for $p\ge5$. For $p=3$ its reduction can be nonzero, which accounts for the smaller modulus. Each remaining nonconstant term has valuation at least $4v_p(z)\ge2v_p(z)+\delta$ because $v_p(z)\ge1$. At $z=0$ the product is one.

We use the one-digit formula
\[
 \binom{pu+b}{p\ell+s}\equiv\binom{u}{\ell}\binom{b}{s}\pmod p
 \qquad(0\le b,s<p,\quad u\in\Zp)
\]
for $\ell\ge0$. For nonnegative integers $u$ take coefficients in $(1+X)^{pu+b}\equiv(1+X^p)^u(1+X)^b$. Continuity gives the general case.

\begin{lemma}\label{gauss}
For any positive $K$, let $h=v_p(pK)$. For $0\le a<p$,
\[
 F_{pK}(pt+a)\equiv(-1)^a
 \big(F_K(t)+2(pK)^2 H_a f_K(t)\big)
             \pmod {p^{2h+\delta}} .
\]
\end{lemma}
\begin{proof}
First take $t$ a nonnegative integer. At $i\ge1$ the two identities in \eqref{cont}, applied at $pi$ and $i$ with lengths $pK,K$, have right sides which agree modulo $p^{2h+\delta}$. Indeed
\[
 D_{pK-1}(pi)=D_{K-1}(i)
     \prod_{\substack{1\le j<pK\\p\nmid j}}(1-(pi)^2/j^2).
\]
Writing $w=v_p(i)$, the factor $D_{K-1}(i)$ has valuation at least
$\max(0,2v_p(K)-2w)$. For $w<v_p(K)$ this follows from
$D_{K-1}(i)=-K^2 f_K(i)/(i(i+K))$, and otherwise from integrality.
Indeed, if $w<v_p(K)$ then $v_p(i+K)=w$ and $f_K(i)$ is integral. Multiplying the difference of the unit product and one by $D_{K-1}(i)$ gives valuation at least
\[
 2+2w+\delta+\max\{0,2v_p(K)-2w\}
 =2+2\max\{w,v_p(K)\}+\delta\ge2h+\delta .
\]
This is the precision needed at a multiple of $p$, irrespective of its own valuation.

For $1\le s<p$ put $z=pi+s$ with $i\ge0$. By \eqref{kern} and the one-digit congruence,
\[
 D_{pK-1}(z)=-\frac{(pK)^2 f_{pK}(z)}{z(z+pK)}
 \equiv-(pK)^2 f_K(i)/s^2\pmod {p^{2h+1}}.
\]
In fact $\binom{pi+s}{pK}\equiv\binom iK$ and
$\binom{p(i+K)+s}{pK}\equiv\binom{i+K}K$ modulo $p$.
The sign is preserved because $(-1)^{pK}=(-1)^K$. Both factors in the denominator reduce to the unit $s$ and the prefactor $(pK)^2$ supplies $2h$ powers of $p$. To iterate \eqref{cont}, put $E_s=(-1)^s F_{pK}(pi+s)$. Then
\[
 E_s-E_{s-1}=2(-1)^s D_{pK-1}(pi+s)
 \equiv 2(pK)^2 f_K(i)\frac{(-1)^{s-1}}{s^2}
 \pmod {p^{2h+1}}.
\]
Summing from $s=1$ through $a$ yields
\[
 F_{pK}(pi+a)\equiv (-1)^a
    \big(F_{pK}(pi)+2(pK)^2H_a f_K(i)\big)\pmod {p^{2h+1}} .
\]
At $a=p-1$ the sum $H_{p-1}$ vanishes modulo $p$ by pairing $s$ and $p-s$. Thus $F_{pK}(pi-1)\equiv F_{pK}(p(i-1))$ to this precision for $i\ge1$. Subtract the two instances of \eqref{cont} at $pi$ and $i$. We have just shown that
\[
 F_{pK}(pi)-F_K(i)
 \equiv-\big(F_{pK}(p(i-1))-F_K(i-1)\big)
 \pmod {p^{2h+\delta}}.
\]
Since $F_{pK}(0)=F_K(0)=1$, induction makes every difference zero modulo this power. Insert the resulting equality into the partial block formula. Approximating any $t\in\Zp$ by its nonnegative truncations is legitimate since each side is a polynomial in $t$ with rational coefficients and $p^{2h+\delta}\Zp$ is closed.
\end{proof}

\begin{lemma}\label{zero}
$W_{pM}(pt)\equiv W_M(t)\pmod {p^{2r+\delta}}$.
\end{lemma}
\begin{proof}
For $j=p\ell+s$ with $0\le s<p$ separate the two kinds of factors in $D_j(N)$,
\[
 D_j(N)=\prod_{i=1}^{\ell}\left(1-\frac{(pM)^2}{(pi)^2}\right)
 \prod_{\substack{1\le i\le j\\p\nmid i}}
 \left(1-\frac{N^2}{i^2}\right)
 =D_\ell(M)\prod_{\substack{1\le i\le j\\p\nmid i}}
 \left(1-\frac{N^2}{i^2}\right).
\]
The second product differs from one by a multiple of $p^{2r}$. For $s=0$ and $\ell>0$ the permitted $i$ run through the complete unit blocks in \eqref{units} with $K=\ell$, gaining $\delta$ further powers. The empty product at $\ell=s=0$ is exactly one. For $s>0$, the first binomial in $f_j(pt)$ is zero modulo $p$ because $\binom0s=0$. In both cases
\[
 f_j(pt)\big(D_j(N)-D_\ell(M)\big)\in p^{2r+\delta}\Zp.
\]
Thus modulo $p^{2r+\delta}$, grouping the $p$ successive $f_j$ in \eqref{W} gives
\[
 W_N(pt)\equiv\sum_{\ell=0}^{M-1}D_\ell(M)
        \big(F_{p(\ell+1)}(pt)-F_{p\ell}(pt)\big),
\]
where $F_0=0$. On the shorter side $f_\ell(t)=F_{\ell+1}(t)-F_\ell(t)$. Hence with $\Delta_j=F_{pj}(pt)-F_j(t)$ the difference of the two expressions is
$\sum_{\ell=0}^{M-1}D_\ell(M)(\Delta_{\ell+1}-\Delta_\ell)$. Shifting and using $\Delta_0=0$ and $D_M(M)=0$ gives
\[
 \sum_{j=1}^M (D_{j-1}(M)-D_j(M))\Delta_j
 =\sum_{j=1}^M \frac{M^2}{j^2} D_{j-1}(M)\Delta_j.
\]
Lemma~\ref{gauss} gives valuation at least $2+2v_p(j)+\delta$ for $\Delta_j$. Even if $j$ has more factors of $p$ than $M$, the total lower bound is $2v_p(M)-2v_p(j)+2+2v_p(j)+\delta=2r+\delta$.
\end{proof}

\subsection{The extra digit at three}
The inverse squares in a block of units sum to $-1$ modulo $3$. We retain their contribution both in the Gauss sum and in the weights of the summation by parts. Two terms will cancel when $3\mid M$.

\begin{lemma}\label{three}
For $p=3$, write $t=b+3u$, $0\le b\le2$. Then
\[
 W_{3M}(3t)\equiv W_M(t)-(3M)^2C_3(M,t)\pmod{3^{2r+1}}.
\]
\end{lemma}
\begin{proof}
Put $\chi=1$ if $b=1$ and $\chi=0$ otherwise. As in Lemma~\ref{zero} write
$\Delta_K(t)=F_{3K}(3t)-F_K(t)$ for $K\ge1$. We first claim that
\begin{equation}\label{thirdgauss}
 \frac{\Delta_K(t)}{(3K)^2}\equiv
 \begin{cases}
 2\chi f_m(u),&K=3m+1,\\
 0,&K\equiv0,2\pmod3
 \end{cases}
 \pmod3.
\end{equation}
The quotient is integral by Lemma~\ref{gauss}. Take first an integer $t\ge0$. For $i\ge1$ the partial block calculation with $a=2$ in that proof gives
\[
 F_{3K}(3i-1)\equiv F_{3K}(3(i-1))
          \pmod{3^{2v_3(3K)+1}}.
\]
Indeed $H_2=3/4$ and that calculation used the stronger modulus at the two unit indices. By \eqref{cont} we obtain
\begin{align*}
 \Delta_K(i)+\Delta_K(i-1)
 &\equiv 2D_{K-1}(i)
 \left(\prod_{\substack{1\le j<3K\\3\nmid j}}
 (1-9i^2/j^2)-1\right)
 \pmod{3^{2v_3(3K)+1}} .
\end{align*}
The expression in parentheses equals $9i^2(K+3\eta)$ for some $\eta\in\mathbb Z_3$. In fact the linear term in $9i^2$ has coefficient congruent to $-2K\equiv K\pmod3$, and every higher term has a second factor $9i^2$. The estimate on $D_{K-1}(i)$ in Lemma~\ref{gauss} gives
\[
 v_3\big(i^2D_{K-1}(i)/K^2\big)\ge
 2v_3(i)-2v_3(K)+\max(0,2v_3(K)-2v_3(i))\ge0.
\]
After division by $(3K)^2$ the right side therefore vanishes modulo $3$ if $3\mid K$. Since $\Delta_K(0)=0$, induction proves this case.

Suppose $3\nmid K$. If $3\mid i$, the factor $i^2$ gives zero modulo $3$. Otherwise write $i=3q+c$ with $c=1,2$. For $K=3m+2$, the first unit factor of $D_{3m+1}(i)$ vanishes modulo $3$, and $D_{3m}(i)$ is integral. For $K=3m+1$ the two binomials of $D_{3m}$ yield
\[
 D_{3m}(3q+c)\equiv
 (-1)^m\binom qm\binom{q+m}m=f_m(q)\pmod3 .
\]
Here the low digits in the upper entries are $c-1$ and $c$, so no borrowing occurs. Since $i^2/K\equiv1$ in the last case, the successive values of
$(\Delta_K(i)+\Delta_K(i-1))/(3K)^2$ at $i=3q+1,3q+2,3q+3$ reduce to
$2f_m(q),2f_m(q),0$. Starting with a zero value at $3q$, the normalized difference thus takes the values $2f_m(q),0,0$ at these three indices. This proves \eqref{thirdgauss} by induction. Truncating the digits of $t$ preserves $b$ and approximates $u$ by nonnegative integers, so continuity gives \eqref{thirdgauss} on $\mathbb Z_3$.

We now repeat the grouping of Lemma~\ref{zero}, keeping its unit products to one further digit. When $j=3\ell$, the product of the unit factors of $D_j(N)$ is $1+N^2\ell$ modulo $3^{2r+1}$. For $j=3\ell+1,3\ell+2$ the contribution of the product minus one still vanishes at this precision, since $3\mid f_j(3t)$ in $\mathbb Z_3$. Also $f_{3\ell}(3t)\equiv f_\ell(t)\pmod3$. The summation by parts in Lemma~\ref{zero} now gives
\begin{align}
 \frac{W_N(3t)-W_M(t)}{N^2}
 &\equiv\sum_{\ell=0}^{M-1}\ell D_\ell(M) f_\ell(t)
 +\sum_{K=1}^M D_{K-1}(M)\frac{\Delta_K(t)}{(3K)^2}\pmod3 .
 \label{threerecombine}
\end{align}
Indeed the coefficient of $\Delta_K(t)$ before division by $N^2$ is $M^2 D_{K-1}(M)/K^2$.

Set $R=\sum_{0\le3m<M}D_{3m}(M)f_m(u)$. By \eqref{thirdgauss} the second sum of \eqref{threerecombine} is $2\chi R$ modulo $3$. In the first sum the multiples of $3$ disappear. For the other two residues the one-digit formula gives
\[
 f_{3m+1}(t)\equiv\chi f_m(u),\qquad
 f_{3m+2}(t)\equiv0\pmod3.
\]
In fact the two low binomials can both be nonzero at residue $s$ only when $s\le b$ and $b+s<3$. This leaves $s=b=1$, with factor $-2\equiv1$. Moreover
\[
 D_{3m+1}(M)\equiv(1-M^2)D_{3m}(M)\pmod3 .
\]
Including the possible endpoint $3m+1=M$ does not change the sum because $D_M(M)=0$. The first sum is therefore $\chi(1-M^2)R$, and the total is $-\chi M^2R$ modulo $3$. If $3\mid M$ this vanishes. Otherwise write $M=3L+c$ with $c=1,2$. The preceding computation for $D_{3m}(3q+c)$ now yields
\[
 R\equiv\sum_{m=0}^L f_m(L)f_m(u)=V_L(u)\pmod3 .
\]
Since $M^2\equiv1$ in this case, the result follows.
\end{proof}

At $M=1$ and $t=1$ the additional term is necessary. Directly,
$W_3(3)=1+8\cdot12+10\cdot30=397$, hence
$W_3(3)-W_1(1)=396\equiv-9\pmod{27}$.

\section{Changing the first digit}\label{descent}
\begin{lemma}\label{digit}
For $1\le a<p$ and $x=pt+a$,
\[
 W_N(x)+W_N(x-1)\equiv N^2 B_M(t)/a^2\pmod {p^{2r+1}} .
\]
\end{lemma}
\begin{proof}
In \eqref{step} write $j=p\ell+s$ with $0\le\ell<M$ and $1\le s\le p$. For every such $j$ we have $D_{j-1}(N)\equiv D_\ell(M)\pmod p$ by separating the multiples of $p$.
For $s<p$ the one-digit formula applied to the two binomials of $D_{j-1}(x)$ gives
\[
 \frac{D_{j-1}(x)}{j^2}\equiv f_\ell(t)\frac{D_{s-1}(a)}{s^2}\pmod p .
\]
In detail, before reduction the two binomial factors are
\[
 \binom{pt+a-1}{p\ell+s-1}
 \quad\text{and}\quad
 \binom{p(t+\ell)+a+s-1}{p\ell+s-1}.
\]
If $a+s-1<p$, their product times $(-1)^{j-1}$ reduces to
\[
 \left((-1)^\ell\binom{t}{\ell}\binom{t+\ell}{\ell}\right)
 \left((-1)^{s-1}\binom{a-1}{s-1}\binom{a+s-1}{s-1}\right)
 =f_\ell(t)D_{s-1}(a).
\]
If $a+s-1\ge p$, the new low digit $a+s-1-p$ of the second upper entry is smaller than $s-1$, so the second binomial vanishes modulo $p$. The same carry occurs in $\binom{a+s-1}{s-1}$ on the right. Division by $j^2$ in either case is division by $s^2$ modulo $p$.
For the last index $j=p(\ell+1)$ the division needs care. By \eqref{kern},
\[
 \frac{D_{j-1}(x)}{j^2}=-\frac{f_j(x)}{x(x+j)}
        \equiv-\frac{f_{\ell+1}(t)}{a^2}\pmod p .
\]
Both denominators on the right are units. Finally,
\[
 \sum_{s=1}^{p-1}\frac{D_{s-1}(a)}{s^2}
 =\frac{1-D_{p-1}(a)}{a^2}=\frac1{a^2}
\]
by telescoping, since the factor at $s=a$ vanishes in $D_{p-1}(a)$. The distinction between the final index and the unit indices now gives, modulo $p$,
\begin{align*}
 &\sum_{s=1}^p\frac{D_{p\ell+s-1}(N)D_{p\ell+s-1}(x)}{(p\ell+s)^2}\\
 &\qquad\equiv D_\ell(M)\left(
 f_\ell(t)\sum_{s=1}^{p-1}\frac{D_{s-1}(a)}{s^2}
 -\frac{f_{\ell+1}(t)}{a^2}\right)
 =D_\ell(M)\frac{f_\ell(t)-f_{\ell+1}(t)}{a^2}.
\end{align*}
Every term is integral in this form. Summing over $\ell$ gives $B_M(t)/(2a^2)$ by \eqref{B}. The multiplier $2N^2$ from \eqref{step} restores the factor two and raises the precision from $p$ to $p^{2r+1}$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{aff}]
Start at $a=0$ with Lemma~\ref{zero} for $p\ge5$ and Lemma~\ref{three} for $p=3$. Multiply the identity of Lemma~\ref{digit} at digit $s$ by $(-1)^s$ and sum from $s=1$ to $a$. The left side telescopes to $(-1)^a W_N(x)-W_N(pt)$ and the right side is $-N^2H_a B_M(t)$. This gives \eqref{Main} with the indicated modulus.
\end{proof}

\section{From the affine sum to an arbitrary odd weight}\label{weights}
\begin{lemma}\label{rec}
Put $V_{-1}=0$. For $k\ge0$,
\[
 (k+1)^3 V_{k+1}(x)+k^3 V_{k-1}(x)
 =(2k+1)(k(k+1)+b_x)V_k(x).
\]
For even $G\in\Zp\langle y\rangle$,
\begin{equation}\label{ends}
 S_N(x;\mathcal T_xG)=N^3\big(V_N(x)G(2N-1)+V_{N-1}(x)G(2N+1)\big).
\end{equation}
\end{lemma}
\begin{proof}
Set $u_x=x(x+1)$. The paired factor $(x-i)(x+i+1)$ is
$u_x-i(i+1)$, so
\[
 A_j(x)=\frac1{(j!)^2}\prod_{i=0}^{j-1}(u_x-i(i+1)),
 \qquad
 u_xA_j(x)=j(j+1)A_j(x)+(j+1)^2 A_{j+1}(x).
\]
In particular the polynomials $A_j(x)$ are linearly independent, having distinct degrees $j$ in $u_x$. The second term in the multiplication rule contributes to index $j$ from the preceding index $j-1$.
Consequently comparison of coefficients of $A_j(x)$ reduces the recurrence to
\begin{align*}
 &(k+1)^3A_j(k+1)+k^3 A_j(k-1)\\
 &=(2k+1)\big((k(k+1)+1+2j(j+1))A_j(k)+2j^2 A_{j-1}(k)\big).
\end{align*}
Take $A_{-1}=0$. For $0\le j\le k$ put $u=k-j$ and $v=k+1+j$. After division by $A_j(k)$, the two ratios on the left are $v/(u+1)$ and $u/(v-1)$ and the last ratio on the right is $j^2/((u+1)(v-1))$. Here we assume $k\ge1$. To see the equality multiply by $(u+1)(v-1)=k(k+1)-j(j-1)$. Write $K=k(k+1)$. The left numerator after clearing this denominator is
\begin{align*}
 &(k+1)^3(k+1+j)(k+j)+k^3(k-j)(k+1-j)\\
 &=\big((k+1)^3+k^3\big)(K+j^2)
   +(2k+1)\big((k+1)^3-k^3\big)j\\
 &=(2k+1)\big((K+1)(K+j^2)+(3K+1)j\big).
\end{align*}
The last step uses $(k+1)^3+k^3=(2k+1)(K+1)$ and $(k+1)^3-k^3=3K+1$. The term on the right multiplying $A_j(k)$ contributes, after division by $2k+1$,
\[
 \big(K+1+2j(j+1)\big)\big(K-j(j-1)\big)
 =(K+1)(K+j^2)+(3K+1)j-2j^4.
\]
The last ratio on the right contributes $2j^4$, exactly the difference. At $j=k+1$ use $\binom{2k+2}{k+1}=2(2k+1)\binom{2k}k/(k+1)$. Larger $j$ give zero. At $k=0$ the assertion is $V_1(x)=b_x$.

To see \eqref{ends}, insert the recurrence for the middle term in \eqref{op}. The summand before the alternating sign is $L_{k+1}+L_k$, where
\[
 L_k=k^3\big(V_k(x)G(2k-1)+V_{k-1}(x)G(2k+1)\big).
\]
Indeed the coefficient of $G(2k+1)$ in $L_{k+1}+L_k$ is
$(k+1)^3V_{k+1}(x)+k^3V_{k-1}(x)$, which is the middle term of \eqref{op} times $V_k(x)$ after evaluating the weight. The other two coefficients are $k^3V_k(x)$ and $(k+1)^3V_k(x)$. The signed sum equals $L_N$ since $L_0=0$ and the alternating signs at all interior indices cancel. Multiplication by the outer $(-1)^{N-1}$ makes the last coefficient positive.
\end{proof}

\begin{lemma}\label{div}
The map $(d,G)\mapsto dY+\mathcal T_xG$ is an isometric bijection from scalars and even restricted series onto the odd restricted series, with the maximum of the coefficient absolute values on each side.
\end{lemma}
\begin{proof}
Write $[y^j]F$ for the coefficient of $y^j$ in $F$ and let $\|F\|=\max_j|[y^j]F|_p$. For a polynomial $F=\sum_j a_j y^j$,
\[
 [y^i]F(y\pm2)=\sum_{j\ge i}\binom ji(\pm2)^{j-i}a_j.
\]
The absolute value is bounded by $\sup_{j\ge i}|a_j|_p$. This same sum converges for a restricted series, and the bound tends to zero with $i$. Thus translations preserve the space and have norm at most one. In \eqref{op} the coefficients involving $2$ in the denominator are integral at all primes under consideration. On a monomial $y^{2i}$ the leading term of \eqref{op} has degree $2i+3$ and coefficient $1/8+1/4+1/8=1/2$. All remaining coefficients are integral and the image is odd by reflection. For a polynomial of degree $2i+3$ subtract twice its leading coefficient times $\mathcal T_x(y^{2i})$ and continue until only a multiple of $Y$ remains. Every subtraction preserves the bound given by the initial maximum norm. This constructs an inverse of norm at most one, unique by the distinct leading degrees. The forward map also has norm at most one. Thus the map preserves the norm. A restricted series is the limit of its polynomial truncations in this norm. The inverses of the truncations are Cauchy, and their coefficientwise limits are restricted since the tails are uniformly small. The two inverse identities pass to the limit by continuity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{odd}]
In the expansion of $V_{pM}(x)$ only indices $j=p\ell$ contribute modulo $p$, by the first binomial of $A_j(pM)$. For $V_{pM-1}(x)$ the same holds by the second binomial, since adding a nonzero low digit to $p-1$ gives a carry. For those indices the one-digit formula gives
\[
 A_{p\ell}(x)\equiv A_\ell(t),\quad
 A_{p\ell}(pM)\equiv A_\ell(M),\quad
 A_{p\ell}(pM-1)\equiv A_\ell(M-1)\pmod p .
\]
Consequently $V_N(x)\equiv V_M(t)$ and $V_{N-1}(x)\equiv V_{M-1}(t)$ with the shorter upper limits $M$ and $M-1$ respectively. Adding gives $B_N(x)\equiv B_M(t)\pmod p$. The series $G$ is even and reduces to a polynomial modulo $p$, so $G(2N\pm1)\equiv G(\pm1)=G(1)\pmod p$. Equation \eqref{ends} becomes
\[
 S_N(x;\mathcal T_x G)\equiv N^3G(1)B_M(t)\pmod{p^{3r+1}}.
\]
The other summand in the decomposition has value $dN W_N(x)$. Multiplication of \eqref{Main} by $dN$ gives, modulo $p^{3r+1}$,
\[
 dN W_N(x)\equiv(-1)^a d\,p S_M(t;Y)-(-1)^a d\,N^3\big(H_a B_M(t)+C_p(M,t)\big),
\]
since $N W_M(t)=p S_M(t;Y)$. Adding the displays proves \eqref{oddmain}.
\end{proof}

\section{Prime powers and the four complementary parameters}
For $x=\sum_{i\ge0}a_i p^i$ with $0\le a_i<p$ put
$x^{(j)}=\sum_{i\ge j}a_i p^{i-j}$, so $x^{(1)}=t$.
The reduction at the start of the proof of Theorem~\ref{odd} gives
\[
 B_{p^m}(x^{(j)})\equiv B_{p^{m-1}}(x^{(j+1)})\pmod p
 \qquad(m\ge1).
\]
Starting from $j=1$, $m=r-1$ and applying this $r-1$ times yields
$B_1(x^{(r)})$. When $r=1$ no step is needed. Since
$V_0=1$, $V_1=b_x$ and $x^{(r)}\equiv a_r\bmod p$, it follows that
\[
 B_{p^{r-1}}(t)\equiv V_1\big((t-\langle t\rangle_{p^{r-1}})/p^{r-1}\big)+1
 \equiv 2(1+a_r(a_r+1))\pmod p,
\]
where $\langle t\rangle_m$ denotes the least residue modulo $m$ (zero for $m=1$). Indeed $t$ has digits $a_1,a_2,\ldots$. Thus for $M=p^{r-1}$ the correction in \eqref{Main} uses only $a_0$ and $a_r$. Indeed the extra term at $p=3$ can enter only for $r=1$, when it is $1$ if $a_1=1$ and zero otherwise.

\begin{corollary}\label{special}
For $p\ge5$, $e\in\{2,3,4,6\}$ put $z=-1/e$, $n=\lfloor p/e\rfloor$, $c=(e-1)/e^2$ and $L_r=S_{p^r}(z;Y)$. Then $L_0=1$ and
\[
 L_r\equiv (-1)^n\big(p L_{r-1}-2(1-c)p^{3r}H_n\big)
                 \pmod {p^{3r+1}}\qquad(r\ge1).
\]
In particular $v_p(L_r)=r$.
\end{corollary}
\begin{proof}
For each listed value of $e$, all units modulo $e$ are represented by $\pm1$. Since $p$ is coprime to $e$, write $p=en+u$ with $u=1$ or $e-1$. Choose
\[
 x=n-p/e=n+pz=-u/e=
 \begin{cases}
 z & (u=1),\\
 -1-z & (u=e-1).
 \end{cases}
\]
For $e=2$ these values coincide. In either case the digit of $x$ is $n$ and the next parameter is $z$. The product formula for $A_j$ in Lemma~\ref{rec} depends only on $x(x+1)$, which is unchanged under reflection. Hence $W_N(x)=W_N(z)$ and $B_N(x)=B_N(z)$ exactly. For $i\ge1$ we obtain
\[
 B_{p^i}(z)=B_{p^i}(x)\equiv B_{p^{i-1}}(z)\pmod p,
 \qquad B_1(z)=1+b_z=2(1-c).
\]
Multiplication of \eqref{Main} by $N=p^r$, followed by this last reduction, gives the claimed recurrence because $p^rW_{p^{r-1}}(z)=pL_{r-1}$. Finally $L_0=V_0(z)=1$. If $v_p(L_{r-1})=r-1$, the leading term $pL_{r-1}$ has valuation $r$, the displayed correction has valuation at least $3r$ and the error has valuation at least $3r+1$. Thus $v_p(L_r)=r$ by induction.
\end{proof}

In the normalization of \cite[Sections 13,16]{Periods}, multiplying $V_k(-1/e)$ by $d_e^k$ gives the four sequences with $d_e=16,27,64,432$, respectively. Indeed the recurrence in Lemma~\ref{rec} changes its triple to $(d_e,d_e(1-2c),d_e^2)$ under this scaling. Thus $L_r$ is the affine moment at the negative base $-d_e$. At $r=1$ the coefficient of $p^3$ is $-2(-1)^n(1-c)H_n$ for all four signatures. This comparison does not change the status of the prime-length second and third moments in \cite{Periods}.

\subsection{An example at two different heights}
Take $p=5$ and $e=3$. Here $n=1$, $H_n=1$, $c=2/9$ and
$2(1-c)=14/9\equiv1\bmod5$. The first step gives
\[
 L_1\equiv-5+5^3=120\pmod{5^4}.
\]
At height two the new modulus is $5^7$, so the term $5L_1$ requires $L_1$ modulo $5^6$. The preceding congruence alone does not supply that precision. Instead, using the exact formula \eqref{W} with $z=-1/3$,
\[
 L_1=5\sum_{j=0}^4 A_j(-1/3)\binom4j\binom{5+j}j
 =\frac{10445}{6561}\equiv7620\pmod{5^6}.
\]
For instance the coefficients $\binom4j\binom{5+j}j$ are $1,24,126,224,126$ and successive $A_j(z)$ are obtained by multiplying by $(z-j+1)(z+j)/j^2$. The second step consequently gives
\[
 L_2\equiv-5\cdot7620+5^6\equiv55650\pmod{78125}.
\]
This illustrates why the shorter length, as well as its available precision, enters the descent.

\subsection{Computing the weight coefficients}
The first two polynomial images of \eqref{op} are
\begin{align*}
 2\mathcal T_x(1)&=Y^3+(2b_x+1)Y,\\
 2\mathcal T_x(Y^2)&=Y^5+(2b_x+9)Y^3+8Y .
\end{align*}
Indeed the two shifted terms in $8\mathcal T_x(Y^2)$ sum to
$(Y-1)^3(Y-2)^2+(Y+1)^3(Y+2)^2=2Y^5+38Y^3+32Y$.
The middle term adds $2Y^5+(8b_x-2)Y^3$.
Eliminating the highest power first, as in Lemma~\ref{div}, gives
\[
\begin{array}{c|ll}
 P & G & d\\\hline
 Y^3&2&-(2b_x+1)\\
 Y^5&2Y^2-2(2b_x+9)&(2b_x+9)(2b_x+1)-8
\end{array}
\]
In particular the coefficient $G(1)$ for the fifth power is
$-4b_x-16$. These values can be substituted directly into \eqref{oddmain}.

For the restricted series $\sum_{j\ge0}p^jY^{2j+1}=Y/(1-pY^2)$, the tail starting at $j=h$ has norm at most $p^{-h}$. Lemma~\ref{div} shows that omitting this tail changes both $d$ and $G(1)$ by elements of $p^h\Zp$. In particular computation modulo $p^h$ needs only $j<h$.

\section{Code and reproducibility}
The public computational supplement is archived at Zenodo, \href{https://doi.org/10.5281/zenodo.25798198}{doi:10.5281/zenodo.25798198} \cite{repro}. The scripts and recorded outputs for this article are in \path{IV_Descenso/}. The finite computations are supplementary and do not certify the general proofs.

With Python 3.9 or later, run \texttt{python3 verify.py} with assertions enabled. The file uses integer binomial coefficients and exact rational arithmetic. It tests $3\,685$ parameter and length choices for Theorem~\ref{aff}, $1\,968$ weighted sums by direct expansion and $48$ rational specializations. At $p=3$ the function \texttt{third\_digit} tests both \eqref{thirdgauss} and Lemma~\ref{three} for $1\le M\le81$ and $0\le t\le80$, giving $6\,561$ pairs of checks. Running \texttt{python3 rational\_three.py} checks the original signed affine sum in $432$ further cases at $p=3$, with all digit pairs and four nonintegral rational choices of $u$. The routine \texttt{compression} uses $p\in\{3,5,7,11,13,17,19\}$ and $M$ from the distinct elements of $\{1,2,3,4,6,p,p^2,2p\}$ with $pM\le1500$. For each choice it checks every first digit at each prescribed $t$. The routine \texttt{weighted} computes the original alternating moment using six pairs $(d,G)$, including monomials of degree up to twelve in $G$. The routine \texttt{rational} clears the exact denominator after subtraction and checks that it is prime to $p$ before reducing the numerator. In the independent CUDA implementation in \path{gpu/residues.cu} the routine \texttt{sumW} updates the unit and valuation of each summand. The routine \texttt{blocks} uses \eqref{B} for the two endpoint values. The device and host runs agreed in all $20\,500$ descent cases, covering primes from $5$ to $101$. These finite tests have no role in the proof.

\section*{Provenance statement}
OpenAI's ChatGPT and Codex assisted substantially with mathematical exploration, development of arguments, literature search, drafting and computational checks. This manuscript combines human-written and AI-generated text. Some parts have been checked and understood by the authors. Independent human review of the complete proof and formal verification remain pending.

\end{document}